\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Three shifts in a bilinear Gowers estimate and primes in a fixed residue class},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\ov}{\overline}
\newcommand{\wh}{\widehat}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cK}{\mathcal K}
\newcommand{\cR}{\mathcal R}
\newcommand{\cH}{\mathcal H}
\newcommand{\cC}{\mathcal C}

\newcommand{\F}{\mathbb F}
\newcommand{\T}{\R/\Z}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother

\begin{document}
\begin{center}
{\LARGE\bfseries Three shifts in a bilinear Gowers estimate\\[4pt]
and primes in a fixed residue class\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $s\ge3$. We give an explicit power saving in Pei's
estimate for a system of $s$ linear forms $x+c_i mn$ with
separate weights on $m$ and $n$, assuming that one of the
functions has small Gowers norm of order $s-1$. The logarithm
of the reciprocal of the saving, for fixed uniformity and
length parameters, is $O(3^{2^{s-2}})$.
The proof treats one group of directions at a time.
Three shifts give a horizontal difference whose distribution
can be separated from the shifts still in use.
A Fourier projection of a dual function permits iteration with
bounded functions.

As an application we obtain a Bombieri--Vinogradov estimate
at level $x^{1/2+2^{-2^{52}}}$ for each fixed nonzero
residue $a$, with absolute values over all moduli coprime to $a$.
This improves the explicit exponent $2^{-2^{319}}$ of Runbo Li
in the fixed-class theorem.
\end{abstract}
\tableofcontents
\clearpage
\section{Linear forms with a product as common difference}\label{sec:results}

How much cancellation in a system of linear forms survives
when the common difference is a product? On $\F_p$, for
distinct $c_1,\ldots,c_s$, the average
\[
  \E_{x,t\in\F_p}\prod_{i=1}^s f_i(x+c_i t)
\]
of $1$-bounded functions is bounded in modulus by the least
of their $U^{s-1}$ norms. This follows by successively
averaging along the kernels of the other $s-1$ forms and
applying Cauchy's inequality. We want to take $t=mn$ with
a separate weight on each of $m$ and $n$. The count of pairs
with a given product now enters the average, and translation
in a kernel need no longer preserve the weight.

Pei \cite[Theorem~1.2]{Pei} proved that a power saving in
the same norm still gives a power saving in this average.
We study the dependence of the latter saving on $s$.
Our application takes $s$ up to seven. Already at this order
the proof in \cite[\S3.2]{Pei} produces a box average in nearly $2^{63}$
directions. We will need at most $993$ directions at the start
of any one step.

\subsect{The bilinear estimate}
Write $e(t)=\exp(2\pi i t)$, $e_p(t)=e(t/p)$, and
$m\sim M$ for $M<m\le2M$. Throughout, $\E$ denotes an
average with uniform probability measure unless otherwise
specified. Complex conjugation is denoted by $\cC$. On a
finite abelian group $G$ use
\[
 \norm{f}_{U^j(G)}^{2^j}
  =\E_{x,h_1,\ldots,h_j\in G}
    \prod_{\omega\in\{0,1\}^j}
      \cC^{|\omega|} f(x+\omega\cdot h).
\]
For $j\ge1$ put $\ell=2^j$ and define
\begin{equation}\label{eq:cost}
 b(\ell)=7\cdot3^{\ell-1}+3\ell^9,\qquad
 A_j=2^{b(2^j)}.
\end{equation}
The first term counts the losses in a recursion with three
copies. The second allows for rational approximation on cubes.

\begin{thm}\label{th:bil}
Fix $s\ge3$, $c>0$ and $0<\gamma\le 1/2$. Let
\begin{equation}\label{eq:eps}
 \eps_0=\tfrac18\min(c,\gamma),\qquad
 \eps_j=\eps_0/(A_1\cdots A_j),\qquad \eps=\eps_{s-2}.
\end{equation}
Suppose $X\ge2$, $p$ is prime and
\begin{equation}\label{eq:range}
 X^\gamma\le M\le N,\qquad X^{1-\eps}\le MN\le X,\qquad
 X^{1-\eps}\le p\le X^{1+\eps}.
\end{equation}
Let $c_1,\ldots,c_s$ be distinct elements of $\F_p$ and
$f_i:\F_p\to\mathbb C$ be $1$-bounded. If
$\min_i\norm{f_i}_{U^{s-1}(\F_p)}\le X^{-c}$, then for any
$1$-bounded sequences $\alpha,\beta$,
\begin{equation}\label{eq:bil}
 \abs{\frac1{MN}\sum_{m\sim M}\sum_{n\sim N}
    \alpha_m\beta_n\E_{x\in\F_p}\prod_{i=1}^s f_i(x+c_i mn)}
       \ll_{s,c,\gamma} X^{-\eps/2^s}.
\end{equation}
\end{thm}

For fixed $c,\gamma$, the logarithm of $2^s/\eps$ is
$O(3^{2^{s-2}})$ as $s$ increases. We claim no uniformity
in $s$ of the implied constant in \eqref{eq:bil}. Pei's
Corollary~C.1 gives a logarithmic cost
$O(2^{32\cdot 2^{s-2}})$, and Li \cite[Appendix~A]{Li}
evaluates the underlying recurrence much more closely for
$s\le7$. Even before estimation, that recurrence uses a step
for each of $\binom{2^\ell}2$ directions at depth $j$ and
multiplies costs from the construction of large cubes.

\subsect{The fixed-class estimate}
Let $\pi(y;q,a)$ count primes up to $y$ in the class of $a$
modulo $q$, and let $\varphi$ be Euler's function.
\begin{thm}\label{th:primes}
Put $\eta=2^{-2^{52}}$. For each fixed integer $a\ne0$,
every $A>0$ and $x\ge3$,
\begin{equation}\label{eq:primes}
 \sum_{\substack{q\le x^{1/2+\eta}\\(q,a)=1}}
 \max_{2\le y\le x}
 \abs{\pi(y;q,a)-\frac{\pi(y)}{\varphi(q)}}
 \ll_{a,A}\frac{x}{(\log x)^A}.
\end{equation}
The conclusion also holds for
$\psi(y;q,a)-y/\varphi(q)$, where $\psi$ counts with the
von Mangoldt weight.
\end{thm}

The maximum is over the endpoint. The same integer $a$
is used for every modulus. The implied constants may be
ineffective through the Siegel--Walfisz theorem. The classical
Bombieri--Vinogradov theorem \cite{Bomb,Vino} allows an
additional maximum over reduced classes at a level
$\sqrt x/(\log x)^{B(A)}$. The conjecture of Elliott and
Halberstam \cite{EH} would allow that maximum at any fixed
exponent below one.

The fixed-class conclusion with an unspecified absolute
$\eta>0$ is due to the author \cite{Fixed}. Li \cite{Li}
corrected a multiplicity count in the amplification, also
addressed in the second version of \cite{Fixed}, and obtained
$\eta=2^{-2^{319}}$. We use his quantitative argument, including
the correction, and change the bilinear input. Both explicit
gains are extremely small. The reason for examining them is
that the largest loss occurs in an estimate for general
functions, well before the final choice of prime factors.

\subsect{Why a third shift helps}
A typical frequency $\xi$ in Pei's argument satisfies
$\|m\xi/p-b\|\ll X^\eps/N$, with $\|\cdot\|$ denoting
distance to the nearest integer on the circle. Shifting $x$
by $nm$ for a short integer $n$ therefore acts almost by a
common scalar on these frequencies. It moves every slope in
a group by the same amount.

Concatenation relates averages of box norms in different
directions. The qualitative theory goes back to Tao and
Ziegler \cite{TaoZiegler}. We will use the one-step inequality of
Kravitz, Kuca and Leng \cite[Lemma~6.1]{KKL}, extending
the subgroup inequality of Kuca \cite[Lemma~2.2]{Kuca}.
For a group of at least two directions we use its finite
form in \cite[Appendix~A]{Pei} twice on a chosen entry.
This gives three independent shifts. A single direction
allows a shorter argument.

For example, at a fixed first coordinate, shifts $20$ and
$8$ leave a second coordinate varying by multiples of $12$.
Shifts $20,13,8$ instead give the form $12u-5v$. The points
in a fixed fibre are spaced by the vector $(5,12)$. In a
square of side $T$ there are at most $1+T/12$ of them.
For arbitrary shifts the spacing is controlled by a greatest
common divisor. We count the short spacings on average. This
lets us take a horizontal difference independently of all
the shifts still needed for the other directions.

The outline is as follows. Sections~\ref{sec:boxes}
and~\ref{sec:shifts} give the operation on boxes. To use it
repeatedly we need a bounded function with small individual
Fourier coefficients. Section~\ref{sec:projection} constructs
one by projecting a dual function. On the rational frequencies
we exploit a divisibility among the first coordinates of a
cube. Sections~\ref{sec:descent} and~\ref{sec:concentration}
iterate the operation. Section~\ref{sec:products} passes from
concentration to \eqref{eq:bil}, following Pei, and
Section~\ref{sec:primes} supplies the parameters in Li's
argument for \eqref{eq:primes}.

\section{Boxes with groups of directions}\label{sec:boxes}

We recall two finite inequalities and specify the distributions
used below. For a finite abelian group $K$ and a nonempty
finite multiset $A$ in $K$, let $\mu_A$ be the law of $a'-a$
for independent uniform samples from $A$. All sums and
differences of multisets count multiplicities. Given a list
$\cK=(A_1',\ldots,A_k')$, draw $u_i$ independently with
law $\mu_{A_i'}$, and put
\[
 D_u F(z)=\prod_{\omega\in\{0,1\}^k}
           \cC^{|\omega|}F(z+\omega\cdot u),\qquad
 \B_{\cK}(F)=\E_{z,u}D_u F(z).
\]
Here $z$ is independent and uniform in $K$. With an empty
list this is $\E_z F(z)$. For $k\ge1$ it is nonnegative.
Indeed, for any one entry $A$ and the remaining list $\cK'$
we have
\begin{equation}\label{eq:square}
 \B_{\cK',A}(F)
  =\E_{z,u'}\abs{\E_{a\in A}D_{u'}F(z+a)}^2.
\end{equation}

\begin{lem}[One vertex and one separation]\label{lem:split}
For $k\ge1$, an arbitrary function $S$ and $1$-bounded
functions $f_\omega$ at the nonzero vertices,
\begin{equation}\label{eq:vertex}
 \abs{\E_{z,u}S(z)\prod_{\omega\ne0} f_\omega(z+\omega\cdot u)}^{2^k}
       \le \B_{\cK}(S).
\end{equation}
Let $\cK(n)$ have length $s-1\ge0$, let $A(n)$ be another
entry, and let $n$ be uniform on a finite set. Put
$h\sim\mu_{A(n)}$, take $u$ from $\cK(n)$ independently
given $n$, and form
\[
  I=\E_{n,z,u,h} F(z)G(z+h)
     \prod_{\omega\ne0}F_\omega(z+\omega\cdot u)
                       G_\omega(z+h+\omega\cdot u).
\]
For fixed $1$-bounded functions at these vertices and
independent copies $n_0,n_1$,
\begin{equation}\label{eq:split}
 |I|^{2^{2s-1}}
 \le \E_{n_0,n_1}
 \B_{\cK(n_0),\,\cK(n_1),\, A(n_0)-A(n_1)}(F).
\end{equation}
\end{lem}

The first inequality is \cite[(A.2)]{Pei}. The second
is the mixed version of \cite[(A.3)]{Pei}, the finite
form of \cite[Lemma~6.1]{KKL}. We give the argument
to keep track of the cost when only part of a list varies.
\begin{proof}
In \eqref{eq:vertex} write $u_i=a_i'-a_i$ and translate $z$
by $\sum_i a_i$. Each argument now uses one sample from
each pair. In the first coordinate, average separately in
$a_1$ and $a_1'$. Bound the product on the face containing
$a_1'$ by one and apply Cauchy's inequality in the remaining
variables. This replaces that face by a conjugated copy of
the face containing $a_1$, with an independent sample. Repeat
for all coordinates. The final product is exactly the box
of $S$ after undoing the translation.

For the second assertion translate $z$ by $-h$ and
use the symmetry of the law of $h$. Then $I=\E_z G(z)Q(z)$,
where
\[
 Q(z)=\E_{n,h,u} F(z+h)
        \prod_{\omega\ne0}
             F_\omega(z+h+\omega\cdot u)G_\omega(z+\omega\cdot u).
\]
Cauchy's inequality gives $|I|^2\le\E_z|Q(z)|^2$.
Open this square with independent choices indexed by $0,1$.
For fixed $n_0,n_1,h_0,h_1$ the result is a mixed box on
the two remaining lists with initial vertex
$F(z+h_0)\ov{F(z+h_1)}$. Vertices using both lists carry
the constant one. At every other nonzero vertex the two
factors combine into one function, independent of the
increments on these lists. Apply \eqref{eq:vertex} in
$2(s-1)$ directions and Jensen's inequality, then
translate the base by $-h_0$. The law of $h_1-h_0$ is
$\mu_{A(n_0)-A(n_1)}$. This gives \eqref{eq:split} since
$2\cdot2^{2(s-1)}=2^{2s-1}$. For $s=1$ the opened square
already gives the right hand side after translation.
\end{proof}

In particular \eqref{eq:split} applies to a pure box,
with $I=\E_n\B_{\cK(n),A(n)}(F)$. For such a box, if further
entries are independent of $n$, leave them in place in
\eqref{eq:split}. Condition on their steps $w$, use the
inequality for $D_w F$ and average by Jensen's inequality,
since $D_u(D_wF)=D_{u,w}F$.

\subsect{Directions on a product group}
Assume \eqref{eq:range} for some $0<\eps<1/16$, with fixed
$\gamma$. In the proof of concentration, $\ell\ge2$ will
denote the initial number of directions. Set
\[
 H=\Z/\lceil10M\rceil\Z,\quad K=H\times\F_p,\quad
 T=\left\lfloor\frac{M}{100(\ell+2)}\right\rfloor,\quad
 R=\lfloor X^{\gamma/4}\rfloor .
\]
We take $X$ sufficiently large. In particular $R=o(T)$
and $MR=o(p)$. Representatives of $H$ begin at zero. Put
\[
 A(\theta,n)=\{(w,-(\theta+n)w):1\le w\le T\}\subset K
       \qquad(\theta\in\F_p,\ 1\le n\le R).
\]
Take an ordered list of nonempty groups of slopes.
Within a group use the same shift $n$ for every slope.
The shifts of distinct groups are independent and uniform
in $[1,R]\cap\Z$. After choosing the shifts use the entries
$A(\theta,n)$ and independent increments as above. Write
$\mathbf s$ for this grouped list, including its slopes,
and $k$ for the total number of entries. Repetitions are
allowed. We use
\begin{align}
 \B_{\mathbf s}(F)&=\E_n\B_{\cK(n)}(F),\notag\\
 \Lambda_{\mathbf s}(V)&=\E_{n,z,u}
       V(z)\prod_{\omega\ne0} f_\omega(z+\omega\cdot u)
       =\langle V,Z\rangle.                                      \label{eq:mixed}
\end{align}
Here $n$ stands for all the shifts, and the $f_\omega$ are
arbitrary fixed $1$-bounded functions on $K$, independent
of the shifts and increments. The inner product is normalized
and linear in the first entry. The dual function $Z$ is
$1$-bounded. For $k\ge1$ we have by \eqref{eq:vertex}
\begin{equation}\label{eq:dual}
       |\langle S,Z\rangle|^{2^k}\le\B_{\mathbf s}(S)
\end{equation}
for every $S$.
We write $\Delta_y F(m,x)=F(m,x+y)\ov{F(m,x)}$ for a
horizontal difference. Bounds may depend on the fixed list
sizes, $\gamma,\eps$ and other fixed exponents, uniformly
in the slopes, shifts and vertex functions.

\section{Removing one direction with three shifts}\label{sec:shifts}

Select a group of size $s$ and remove one of its slopes.
Replace what is left of this group by three copies, each
with its own independent shift. Drop empty groups and
leave the other groups alone. Write $\mathbf s'$ for the
resulting list. We use $s$ locally for the chosen group
size, independently of the order in Theorem~\ref{th:bil}.

\begin{lem}\label{lem:three}
For any $1$-bounded $W$ and fixed functions in \eqref{eq:mixed},
there are mixed boxes on the new list with
\[
  B=\E_{|y|\le8MR}|\Lambda'_{\mathbf s',y}(\Delta_y W)|
\]
such that
\begin{align}
 |\Lambda_{\mathbf s}(W)|^{2^{4s-2}}&\ll R^{-2}+\sqrt B
                         &&(s\ge2),\label{eq:three}\\
 |\Lambda_{\mathbf s}(W)|^2&\ll R^{-1}+X^{o(1)}B
                         &&(s=1).\label{eq:single}
\end{align}
The new vertex functions may depend on $y$, and are independent
of the shifts and increments in the new list. If the list is
empty we use $\E_z\Delta_y W(z)$.
\end{lem}

\begin{proof}
Let $w$ be the increments outside the chosen group, including
in their law the average over the other shifts. Index the
vertices by $(\omega,\nu)$, with $\omega$ in the chosen group.
Set
\[
 F_w(z)=W(z)\prod_{\nu\ne0} f_{0,\nu}(z+\nu\cdot w).
\]
For fixed $w$, combining the other factors in the same way
gives the mixed product $I$ in Lemma~\ref{lem:split}, with
$F=F_w$ and the slope $\theta$ being removed in the last
entry.

\emph{One slope in the group.}
Here the other face gives a single $1$-bounded $G_w(z+h)$,
with $h=(t,-(\theta+n)t)$. The first coordinate $t$ is
independent of $n$ and has point masses at most $1/T$.
As in the proof of \eqref{eq:split} translate to put
$G_w$ at the base, but this time apply Cauchy's inequality
in $w,t,z$, keeping just $n$ inside the square. Thus
\[
 |\Lambda_{\mathbf s}(W)|^2
  \le \E_{w,t,z}\abs{\E_n F_w(z+(t,-(\theta+n)t))}^2
  = \E_{t,n_0,n_1}\E_{w,z}\Delta_{(n_1-n_0)t}F_w(z).
\]
The inner average for fixed $y=(n_1-n_0)t$ is a mixed box
of $\Delta_y W$ on the other groups. We take its modulus
after the average in $w$. The atom at zero has mass at
most $1/R+1/T$. Each $y\ne0$ has at most $2\tau(|y|)$
choices of $t$, and each difference $n_1-n_0$ has probability
at most $1/R$. This proves \eqref{eq:single} since
$|y|\le RT$, $T\asymp_\ell M$ and $\tau(|y|)=X^{o(1)}$.
With other slopes in the same group, those slopes would
still use the two shifts. The constraint $n_1-n_0\mid y$
would then prevent independent averaging. This is where
we use a third shift.

\emph{The two separations for $s\ge2$.}
For fixed $w$, apply \eqref{eq:split} to the mixed product
and then apply the pure case of \eqref{eq:split} to the
new difference, varying just one of the two indices and
conditioning on the other. At each application precisely
$s$ entries depend on the index being separated. The result,
with $E_i=A(\theta,n_i)$, has the three copies of the
remaining $s-1$ slopes, with independent $n_0,n_1,n_2$,
and one further entry
\[
                   \cA=(E_0-E_2)-(E_1-E_2).
\]
The two samples from $E_2$ are independent for fixed $n_2$.
The total power on the left, taking the average in $w$ by
Jensen's inequality, is $(2^{2s-1})^2=2^{4s-2}$.

\emph{Conditioning on the first coordinate.}
Keep $n_0,n_1,n_2$ fixed. For one sample from $\cA$ write
$(v,-\theta v+\beta)$ for its coordinates and $\pi(v,\beta)$
for its probability. Put $\pi_1(v)=\sum_\beta\pi(v,\beta)$.
Use \eqref{eq:square} with this last entry. If $u$ denotes
the increments of the three copies, the inner average in
\eqref{eq:square} is now applied to $D_u F_w$. Condition on
$v$ inside the square and apply Jensen's inequality. After
expanding the conditional square and translating the base,
we get a horizontal difference with weights
\begin{equation}\label{eq:lambda}
 \lambda(y)=\sum_{v:\pi_1(v)>0}
       \frac{\sum_\beta\pi(v,\beta)\pi(v,\beta+y)}{\pi_1(v)} .
\end{equation}
In particular $\sum_y\lambda(y)=1$ and
$\lambda(y)\le\sum_v\max_\beta\pi(v,\beta)$.

More explicitly, the bound is the average over the triple of
shifts of
\[
       \sum_y \lambda(y)\,\E_{w,u,z}D_u(\Delta_y F_w)(z).
\]
We have used the symmetry of $\lambda$ to choose the order
of the difference. Expanding $\Delta_y F_w$ gives
$\Delta_y W$ at the origin and $1$-bounded functions of the
other vertex arguments. Thus the inner average, denoted by
$J(n_0,n_1,n_2,y)$, has the new mixed form, with just the
three shifts still fixed. It is nonnegative by
\eqref{eq:square}, applied for each $w$ to one of the
$3(s-1)>0$ entries of the three copies. Hence
\begin{equation}\label{eq:j}
 \E_{n_0,n_1,n_2}|J(n_0,n_1,n_2,y)|
             =|\Lambda'_{\mathbf s',y}(\Delta_y W)|.
\end{equation}

\emph{Counting the spacings.}
Write $a=n_0-n_2$, $b=n_1-n_2$ and $D=\max(|a|,|b|)$.
For $D>0$ put $g=\gcd(a,b)>0$. The four samples in
$[1,T]$ defining one element of $\cA$ satisfy
\begin{equation}\label{eq:spacing}
 v=w_0-w_2-w_1+w'_2,\qquad
 \beta+n_2v=-aw_0+bw_1.
\end{equation}
All first coordinates here lift uniquely, and the second
relation after removal of $\theta$ has size $O(MR)=o(p)$.
For fixed $v,\beta$ there are $O(1+Tg/D)$ choices of
$w_0,w_1$, since the step in a fibre has maximum coordinate
$D/g$. This includes the case of one zero coefficient. There
are at most $T$ choices for the other two samples. Since
$D\le R=o(T)$, division by $T^4$ and summation over $v$ give
\begin{equation}\label{eq:spacingcost}
                \lambda(y)\ll \frac{g}{MD},\qquad |y|\le8MR
\end{equation}
on the support, with $y$ lifted to the integers.

If $D=0$, which has probability $R^{-2}$, bound the whole
average by one. For $D>0$, condition on $n_2$ and write
$(a,b)=g(a',b')$ as a multiple of a primitive pair.
There are $O(h)$ primitive pairs of height
$h=\max(|a'|,|b'|)$, with at most $R/h$ multiples.
Consequently
\[
 \mathbb P(D>0,\ Rg/D>L)\ll L^{-1}\qquad(L\ge1)
\]
by summing over $h<R/L$. On the remaining triples with $D>0$
the weights in \eqref{eq:spacingcost} are $O(L/(MR))$.
Using \eqref{eq:j}, the whole bound is
$O(R^{-2}+L^{-1}+LB)$. Take $L=B^{-1/2}$, or let $L$ tend
to infinity if $B=0$.
\end{proof}

\section{Projecting the dual function}\label{sec:projection}

Write $V_m(x)=V(m,x)$ and
$\wh V_m(\xi)=\E_x V_m(x)e_p(-\xi x)$.
We consider functions vanishing outside $m\sim M$ with
\begin{equation}\label{eq:support}
 \wh V_m(\xi)\ne0\quad\Longrightarrow\quad
 \norm{m\xi/p-b}\le C X^\eps/N .
\end{equation}
Here $b\in\T$ is common to the rows and $C\ge1$ is fixed.
For $d\ge0$ define
\begin{align}
 \cR(d)&=\left\{\xi\in\F_p:
      \norm{\xi/p-a/q}\le\frac{X^{d\eps}}{MN}
      \text{ for some }1\le q\le X^{d\eps},\ a\in\Z\right\},
       \label{eq:arcs}\\
 \mathcal E_d(V)&=\E_{m\in H}
          \sum_{\xi\in\cR(d)}|\wh V_m(\xi)|^2 .                 \label{eq:mass}
\end{align}
We retain the factor $1/|H|$ even on the supported rows.
By counting fractions and using $p/(MN)\le X^{2\eps}$,
\begin{equation}\label{eq:rsize}
                         |\cR(d)|\ll X^{(3d+2)\eps}.
\end{equation}

The next step in the recursion requires small individual
Fourier coefficients. Simply deleting the largest ones from
$V$ can make its supremum norm too large for
Lemma~\ref{lem:three}. Instead we use a projection of $Z$
in \eqref{eq:mixed}. There are two scales. The larger one
is needed to find a rational frequency on a graph. The
smaller one controls the mass that we ask to be small in
\eqref{eq:mass} after taking a difference.

\subsect{The input on graphs}
For a partial map $f:H\to\F_p$ let $p_k(f)$ be the
probability that a uniform cube
$(m_\omega=m+\omega\cdot h)_\omega$ in $H$, with all $k+1$
parameters independent, lies in the domain of $f$ and satisfies
\[
             \sum_\omega(-1)^{|\omega|} f(m_\omega)=0
                      \quad\text{in }\F_p.
\]
Use the constants
\begin{align}
  S_k&=k(k+1)/2,\quad n_k=k(S_k+2),\quad J_k=S_k(2k-1)^2,
       \notag\\
  \beta_k^{-1}&=100k(S_k+1)(k+J_k),\qquad
  G_k=\prod_{l=k}^{n_k-1}\left(2+\binom{l}{k-1}\right).
                                                       \label{eq:graphpar}
\end{align}

\begin{lem}[Pei {\cite[Lemma~3.4 and Appendix~C]{Pei}}]\label{lem:graph}
Let $k\ge1$, $u>0$, $L\ge1$ and suppose
\[
 L>G_k u,\qquad L\eps\le\gamma\beta_k,\qquad
 D>\max(kJ_kL,1+kL).
\]
If $f$ is defined on a subset of $m\sim M$, satisfies
$\|m f(m)/p-b\|\ll X^\eps/N$ there and
$p_k(f)\gg X^{-u\eps}$, some value of $f$ belongs to
$\cR(D)$.
\end{lem}

We use this result with the ranges \eqref{eq:range} and
the group $H$ above. The upper bound $k\le t$ in Pei's
notation is an indexing convention, with $t$ arbitrarily
large. All the constants in \eqref{eq:graphpar} depend only
on $k$. The statement is uniform for a common centre $b$.
In particular, the proof in \cite[\S3.5]{Pei} uses the
same $b$ at every vertex of a cube, and all its inequalities
are independent of $b$. We use this uniformity also when the
centre or the partial map varies along a sequence of $X$.

\subsect{A bounded multiplier}
Fix $D\ge1$ with
\begin{equation}\label{eq:tiny}
              (2^k+10)(D+1)\eps\le\gamma/2 .
\end{equation}
Let $\phi$ be a smooth function between zero and one on
$\R$, equal to one on $[-1,1]$ and zero outside $[-2,2]$.
Denote by $\phi_w$ the periodization of $\phi(t/w)$.
Set $w=CX^\eps/N$, $Q=X^{D\eps}$ and $v=Q/(MN)$.
For $1\le Q_1\le Q$ consider
\begin{equation}\label{eq:cut}
 P_{m,Q_1}(t)=\phi_w(mt-b)
       \sum_{\substack{a/q\bmod 1\ {\rm reduced}\\q\le Q_1}}
           \phi_v(t-a/q).
\end{equation}
The width $v$ is kept the same for all $Q_1$. By
\eqref{eq:tiny} the bumps at different fractions are disjoint.

\begin{lem}\label{lem:cut}
For $m\sim M$, the sum of the absolute values of the
Fourier coefficients of $P_{m,Q_1}$ is $O_\phi(\tau(m)^2)$.
The same bound holds for
$P_m=\phi_w(m\,\cdot-b)-P_{m,Q}$.
\end{lem}

\begin{proof}
The first factor has Fourier norm $O_\phi(1)$ by the
rapid decay of the Fourier transform. Fractions contributing
to the product have
$\norm{ma/q-b}\le 2w+2mv$. Since $Q^2(w+mv)=o(1)$,
all their values $ma/q$ agree modulo one by spacing. If
there is one such value, write it as a reduced fraction $c/d$.
We may sum over all fractions with $ma/q=c/d\bmod 1$,
since the additional summands give zero in the product.

Write $e=\gcd(m,q)$. Then $q=de$, $e\mid m$ and
$(m/e,d)=1$. For a fixed admissible $e$ the numerator
satisfies
\[
            (m/e)a\equiv c\bmod d,\qquad (a,e)=1 .
\]
This determines one class modulo $d$ before the coprimality
condition, also when $d=1$. Apply M\"obius inversion to that
condition. For each divisor $f\mid e$ the constraint $f\mid a$
either gives no terms or leaves one class modulo $df$,
since any contributing $f$ is coprime to $d$. The fractions
then form a translate of the subgroup of order $e/f$.

For a translate of a subgroup of order $h$, summing the
bumps retains only Fourier indices divisible by $h$. The
Fourier norm of their sum is therefore at most
\[
       O_\phi\left(\sum_{n\in\Z} hv(1+hv|n|)^{-2}\right)
                 \ll_\phi 1+hv\ll 1 ,
\]
since $hv\le Qv=o(1)$. There are at most $\tau(m)^2$
choices of $e,f$. Multiplying Fourier series proves the
lemma.
\end{proof}

All these multipliers evaluated at $t=\xi/p$ act on the
physical row with supremum norm at most $X^{o(1)}$.
Indeed each Fourier mode of the multiplier acts by a
translation in $x$, and $\tau(m)=X^{o(1)}$ uniformly here.

\subsect{A divisibility on a rational cube}
The next estimate concerns a full set of frequencies in
each row. Selecting one frequency per row here would
lose the size of that set.

\begin{lem}\label{lem:packet}
Suppose $b=0$, \eqref{eq:tiny} holds and $1\le d\le D$.
Let $S$ vanish off $m\sim M$, with $\|S\|_\infty\le X^{o(1)}$.
Suppose each $\xi$ in the support of $\wh S_m$ satisfies
$\norm{m\xi/p}\le2w$ and
\[
 \norm{\xi/p-a/q}\le 2v,\qquad
             (a,q)=1,\qquad X^{d\eps}<q\le Q .
\]
Then $\B_{\mathbf s}(S)\le X^{-d\eps+o(1)}$.
\end{lem}

\begin{proof}
Since $\|ma/q\|\le2w+2mv=o(1/q)$, every such $q$ divides
$m$. Fix the increments of the box and the base row $m$.
A nonzero average over $x$ requires a choice of one frequency
at each vertex with zero alternating sum in $\F_p$, by
Fourier expansion. The alternating sum of the corresponding
fractions must be integral. Its denominator is at most
$Q^{2^k}$ and its distance to an integer is at most
$2^{k+1}v$, with $2^{k+1}vQ^{2^k}=o(1)$ by \eqref{eq:tiny}.
In particular the denominator at the origin satisfies
\begin{equation}\label{eq:lcm}
       q\mid \operatorname{lcm}_{\omega\ne0}m_\omega,
                  \qquad q\mid m .
\end{equation}
All $m_\omega$ lie in $(M,2M]$. The increments of the
first coordinate lift to integers $h_i\in[-M,M]$ with
$m_\omega=m+\omega\cdot h$ over the integers. Indeed
differences along parallel edges agree modulo $|H|>2M$.

Condition on $m$ and the shifts. For each prime power
$l^e\parallel q$ at least one nonzero $\omega$ must have
$\omega\cdot h=0\bmod l^e$. Each choice of $\omega$ gives
exactly $(l^e)^{k-1}$ solutions modulo $l^e$, since some
coefficient is one. By the Chinese remainder theorem the
number of classes of $h$ modulo $q$ is at most
\[
                 (2^k-1)^{\omega(q)}q^{k-1},
\]
where $\omega(q)$ counts the distinct prime factors.
Each class has $O_k((M/q)^k)$ lifts in the box since
$q\le M$. The increments are independent and each first
coordinate has point masses $O_\ell(1/M)$. Thus for given
$q$ the probability is at most $q^{-1}X^{o(1)}$. There
are only $\tau(m)$ choices of $q$ in \eqref{eq:lcm}.
For all increments that pass this test we bound the
average over $x$ by $\|S\|_\infty^{2^k}=X^{o(1)}$,
which proves the result.
\end{proof}
\subsect{The dual projection}
\begin{prop}\label{prop:dual}
Fix $r\ge1$ and $a\ge4r$. Set
\begin{equation}\label{eq:graphcost}
 u=2^{k+1}a,\qquad L=1+uG_k,\qquad D=2+kJ_kL.
\end{equation}
Assume \eqref{eq:tiny} and $L\eps\le\gamma\beta_k$.
Take $d=D$, or, if $b=0$, allow $d=2^{k+2}r$.
Suppose along a sequence $X\to\infty$ the $1$-bounded
function $V$ satisfies \eqref{eq:support}, vanishes off
$m\sim M$ and obeys
\begin{equation}\label{eq:input}
 |\Lambda_{\mathbf s}(V)|\ge X^{-r\eps-o(1)},\qquad
       \mathcal E_{d+1}(V)=o(|\Lambda_{\mathbf s}(V)|^2).
\end{equation}
There is a $1$-bounded $W$, vanishing off the same range
and satisfying \eqref{eq:support} with $2C$, such that
\begin{equation}\label{eq:output}
 |\Lambda_{\mathbf s}(W)|\ge X^{-2r\eps-o(1)},\qquad
 \E_m\max_{\xi\in\F_p}|\wh W_m(\xi)|^2=o(X^{-2a\eps}).
\end{equation}
\end{prop}

\begin{proof}
\emph{One frequency in each row.}
For each $m\sim M$ choose $f(m)$ maximizing
$|\wh Z_m(\xi)|$ subject to
\[
  \norm{m\xi/p-b}\le2w,\qquad \xi\notin\cR(D).
\]
Leave the function undefined on empty rows and elsewhere.
At each selected row let $S_m(x)$ be $e_p(f(m)x)$ times
a unit scalar making its inner product with $Z_m$ nonnegative.
Set the other rows equal to zero. The average of the row
maxima, counting empty rows as zero, is $\langle S,Z\rangle$.
By \eqref{eq:dual},
\[
    |\langle S,Z\rangle|^{2^k}\le\B_{\mathbf s}(S)
                                    \ll_{\ell,k}p_k(f).
\]
Indeed, averaging over $x$ forces the alternating relation,
and each first-coordinate step has density $O_\ell(1)$
with respect to uniform measure on $H$. If the average
of the maxima were $\gg X^{-2a\eps}$ along a subsequence,
Lemma~\ref{lem:graph} with \eqref{eq:graphcost} would
give $f(m)\in\cR(D)$ for some $m$. Hence the average is
$o(X^{-2a\eps})$.

\emph{Removing the rational arcs.}
On $m\sim M$ set
$\wh U_m(\xi)=P_m(\xi/p)\wh Z_m(\xi)$, with $P_m$ as
in Lemma~\ref{lem:cut}. Elsewhere put $U=0$. We claim
\begin{equation}\label{eq:inner}
             \langle V,U\rangle=\langle V,Z\rangle+o(|\Lambda_{\mathbf s}(V)|).
\end{equation}
The factor $\phi_w$ is one on the support of $\wh V_m$.
When $d=D$, all the removed frequencies lie in $\cR(d+1)$.
Thus \eqref{eq:inner} follows by Parseval and Cauchy's
inequality from \eqref{eq:input} and $\|Z\|_2\le1$.

For the other choice, $b=0$ and $d=2^{k+2}r\le D$.
First consider the removed fractions with $q\le X^{d\eps}$.
Although the bump has width $v$, on the support of
$\wh V_m$ we have $q\mid m$ and $2mv=o(1)$, whence
\[
             \norm{\xi/p-a/q}\le w/m\le X^{(d+1)\eps}/(MN)
\]
for large $X$. So the same argument applies to these
fractions. For the rest put
\[
 \wh S_m(\xi)=\big(P_{m,Q}(\xi/p)-P_{m,X^{d\eps}}(\xi/p)\big)
                   \wh Z_m(\xi)
\]
on the supported rows and zero elsewhere.
By Lemma~\ref{lem:cut}, $\|S\|_\infty\le X^{o(1)}$.
The multiplier lies in $[0,1]$, so that
$\langle S,Z\rangle\ge\|S\|_2^2$. By \eqref{eq:dual}
and Lemma~\ref{lem:packet},
\[
   \|S\|_2^{2^{k+1}}\le\B_{\mathbf s}(S)\le X^{-d\eps+o(1)} .
\]
Thus $|\langle V,S\rangle|\le X^{-2r\eps+o(1)}=o(|\Lambda_{\mathbf s}(V)|)$,
which proves \eqref{eq:inner} in this case too.

\emph{Normalization.}
We have $\|U\|_2\ge X^{-r\eps-o(1)}$ by \eqref{eq:inner}.
Again the multiplier lies in $[0,1]$, and hence
$\langle U,Z\rangle\ge\|U\|_2^2$. Divide $U$ by
$\max(1,\|U\|_\infty)=X^{o(1)}$ using Lemma~\ref{lem:cut}.
This gives the first assertion of \eqref{eq:output}.
The multiplier vanishes on $\cR(D)$ and outside the
doubled window. The second assertion follows from the
bound for the row maxima at the start of the proof,
since each Fourier coefficient of $Z_m$ has modulus
at most one.
\end{proof}

\section{Iteration and the cost of the estimate}\label{sec:descent}

Apply the operation of Lemma~\ref{lem:three} to the
\emph{first} group. Put its three copies at the front of the
list, so the first copy is processed in full before the next
one. For instance, starting at size three the first steps
on the group sizes are
\[
  (3)\longrightarrow(2,2,2)\longrightarrow(1,1,1,2,2)
     \longrightarrow(1,1,2,2)\longrightarrow(1,2,2)
     \longrightarrow(2,2).
\]
Each arrow uses one horizontal difference. The number of
directions may increase, but the size of the group being
replaced decreases by one in each of its children.

\subsect{One step}
At a nonempty list let $k$ be its total size and $s$ its
first group size. Put $k'=k-s+3(s-1)$ and, given a cost
$r\ge1$, put
\begin{equation}\label{eq:recur}
 r'=\begin{cases}
  2^{4s}r &(s\ge2),\\
  4r &(s=1),
 \end{cases}\quad
 H'=\begin{cases}
  1+2^{k'+2}r' & (k'>0),\\
  1 & (k'=0),
 \end{cases}
 \qquad a=4(H'+r'+1).
\end{equation}
Use these choices in \eqref{eq:graphcost}. The letter $H'$
is an exponent for a set of frequencies.

\begin{lem}\label{lem:step}
Assume the hypotheses of Proposition~\ref{prop:dual} with
\eqref{eq:recur}. If $k'>0$, the new list admits a mixed
box and a $1$-bounded $V'$ supported on $m\sim M$ satisfying
\eqref{eq:support} with centre zero and constant $4C$, with
\[
 |\Lambda'_{\mathbf s'}(V')|\ge X^{-r'\eps-o(1)},\qquad
            \mathcal E_{H'}(V')\le X^{-3r'\eps}.
\]
If $k'=0$, the hypotheses are impossible for all sufficiently
large $X$ along the given sequence.
\end{lem}

\begin{proof}
Choose $W$ by Proposition~\ref{prop:dual} and use
Lemma~\ref{lem:three}. Since $r'\eps<\gamma/2$ by
\eqref{eq:graphcost} and $L\eps\le\gamma\beta_k$,
the terms $R^{-2}$ in \eqref{eq:three} and $R^{-1}$ in
\eqref{eq:single} are negligible. We get
\begin{equation}\label{eq:meancorr}
 \E_{|y|\le8MR}|\Lambda'_{\mathbf s',y}(\Delta_y W)|
              \ge X^{-r'\eps-o(1)} .
\end{equation}
Indeed, for $s\ge2$ the cost is $2r\cdot 2^{4s-2}\cdot 2$,
and for $s=1$ it is $2r\cdot 2$.
For any $\xi\in\F_p$,
\begin{equation}\label{eq:dy}
 \wh{(\Delta_y W)}_m(\xi)=
  \sum_{\alpha\in\F_p}\wh W_m(\alpha)
              \ov{\wh W_m(\alpha-\xi)}e_p(\alpha y).
\end{equation}
The two frequencies in each term have the same window
centre, giving the asserted support for the difference.

We record the short large-sieve calculation used in
\cite[(3.32)--(3.34)]{Pei}, here for unit step. For
coefficients $c_\alpha$ supported in
$\norm{m\alpha/p-b}\le2CX^\eps/N$, we have
\begin{equation}\label{eq:sieve}
 \E_{|y|\le8MR}\abs{\sum_\alpha c_\alpha e_p(\alpha y)}^2
       \ll X^{3\eps}\log(2M)\sum_\alpha|c_\alpha|^2 .
\end{equation}
The points $\alpha/p$ are within $2CX^\eps/(mN)$ of
$(b+i)/m$, $i\bmod m$. Each cluster contains
$O(1+pX^\eps/(MN))=O(X^{3\eps})$ points. For two distinct
centres at circular distance $h/m$ the corresponding
geometric average has modulus $O(1/h)$, since the averaging
interval has length at least $M$ and the cluster radii
are $o(1/m)$. Within a cluster use one. The row sum bound
for this matrix of moduli gives \eqref{eq:sieve}.

For \eqref{eq:dy} the sum of squares of the coefficients
is at most $\max_\alpha|\wh W_m(\alpha)|^2$ by Parseval.
Hence by \eqref{eq:output} and \eqref{eq:rsize},
\[
 \E_{|y|\le8MR}\mathcal E_{H'}(\Delta_y W)
      \ll X^{(3H'+6-2a)\eps}=o(X^{-8r'\eps}).
\]
The proportion of $y$ with mass exceeding $X^{-3r'\eps}$
is $o(X^{-5r'\eps})$. Every correlation in \eqref{eq:meancorr}
has modulus at most one. Among the remaining $y$ there
is one with correlation of modulus at least $X^{-r'\eps-o(1)}$.
Take $V'=\Delta_y W$. In the empty case, the correlation is
$\E_{m}\wh V'_m(0)$. Its square in modulus is at most
$\mathcal E_1(V')$ by Cauchy's inequality, a contradiction.
\end{proof}

\subsect{Counting all steps}
Start with one group of length $\ell=2^j$ and $r=2^\ell$.
At every step use \eqref{eq:recur}, replacing $r$ by $r'$.
Take $d=D$ for the first list, and $d=2^{k+2}r$ for all
later lists. The output $H'$ of a nonterminal step is then
exactly $d+1$ for the next one.

\begin{lem}\label{lem:budget}
Let $D_*$ be $D$ at the first step. If
$0<\eps\le\gamma/A_j$ with \eqref{eq:cost}, then
\eqref{eq:tiny} and $L\eps\le\gamma\beta_k$ hold at every
step. Moreover
\begin{equation}\label{eq:budget}
              3(D_*+1)+2\cdot 2^\ell+5\le A_j .
\end{equation}
\end{lem}

\begin{proof}
There are $3^{\ell-1}$ steps on groups of size one.
The sum of the sizes of all selected groups starting with
size $\ell$ is $v_\ell$ with $v_0=0$ and
\[
 v_\ell=\ell+3v_{\ell-1}=\frac{3^{\ell+1}-2\ell-3}4 .
\]
Thus the logarithm to base two of the final $r'$ is
\[
  \ell+4v_\ell-2\cdot3^{\ell-1}=7\cdot3^{\ell-1}-\ell-3 .
\]
The total size at the start of any step is at most
$h=1+\ell(\ell-1)$. Indeed the first copy has at most
two waiting copies of size $\ell-1$, giving the bound
inductively from $h_1=1$ by $h_\ell=h_{\ell-1}+2(\ell-1)$.
This gives $h_{32}=993$. Intermediate lists inside the two
separations are not used in the graph lemma.

Write $\lg=\log_2$. We have
$\beta_k^{-1}\le1000 k^7$, $D\le6k^5L$ and
$\lg u\le\lg r'+2h+8$ by \eqref{eq:recur}.
Also
\[
 \lg G_k\le (7+4\lg k)k^4 .
\]
For $k=1$ this follows from $G_1=9$. For $k\ge2$,
$n_k\le2k^3$, $n_k-k\le k^3$ and
$2+\binom{l}{k-1}\le3(2k^3)^{k-1}$ in \eqref{eq:graphpar}.
This suffices for the displayed bound, also given in
\cite[Appendix~A]{Li}.

All costs in the statement are covered by
\[
              A'=2^{h+14}(h+1)^8\max L,
\]
where the maximum is over the steps. In fact $A'$ exceeds
each $\beta_k^{-1}L$ and $2(2^k+10)(D+1)$, and
$L\ge r$ at the initial step. Using $\lg L\le 1+\lg u+\lg G_k$,
we obtain
\begin{align*}
 \lg A'&\le 7\cdot3^{\ell-1}+3h+23+8\lg(h+1)
                   +(7+4\lg h)h^4\\
       &\le 7\cdot3^{\ell-1}+3\ell^9.
\end{align*}
For the last inequality, at $\ell=2,4,8,16$ rounding
each logarithm of $h,h+1$ up to an integer gives upper
bounds $1263$, $656\,997$, $327\,236\,273$ and
$131\,562\,700\,689$ for the terms after $7\cdot3^{\ell-1}$.
For powers of two $\ell\ge32$ use $h\le\ell^2$,
$\lg\ell\le\ell/6$, $3h+23+8\lg(h+1)\le\ell^9$ and
$7+4\lg h\le2\ell$. This proves $A'\le A_j$.
\end{proof}

\section{Concentration in a moving window}\label{sec:concentration}

We can now give the strengthened form of
\cite[Proposition~3.1]{Pei}. The window at row $m$ is
specified by $m\xi/p$ whereas the set of rational frequencies
in the conclusion does not depend on $m$.

\begin{prop}\label{prop:conc}
Let $\ell=2^j$ with $j\ge1$ and assume \eqref{eq:range}
with $0<\eps\le\gamma/A_j$. Put $P=2^\ell$ and $D_*$ as
in Lemma~\ref{lem:budget}. Let $V$ be $1$-bounded, vanish
off $m\sim M$ and satisfy \eqref{eq:support}. If for some
$1$-bounded functions $g_i$ on $\F_p$ and slopes $\theta_i$
in $\F_p$,
\begin{equation}\label{eq:corr}
   \abs{\E_{(m,x)\in K}V_m(x)\prod_{i=1}^{\ell}g_i(x+\theta_i m)}
                              \gg X^{-\eps},
\end{equation}
then
\begin{equation}\label{eq:conc}
                     \mathcal E_{D_*+1}(V)\gg X^{-2P\eps}.
\end{equation}
The implied constant may depend on the lower bound in
\eqref{eq:corr}, on $C$ and on the fixed parameters.
\end{prop}

\begin{proof}
We first recall the reduction of Pei \cite[(3.9)]{Pei}.
For every $1\le n\le R$, Parseval gives
\[
  \|V_m(\,\cdot+nm)-e(nb)V_m\|_2\ll CX^\eps R/N=o(X^{-\eps}),
\]
by \eqref{eq:range} and $\gamma\le 1/2$. Translating $x$
by $nm$ in \eqref{eq:corr} shows that the same lower bound
holds with $\theta_i+n$ in place of each $\theta_i$.

For a fixed $n$, average the integrand over translations
of the base by elements of $A(\theta_1,n)$. The first
factor $g_1$ is constant along these translations on the
relevant range. Apply Cauchy's inequality to remove it
and open the square. This gives a product over a pair of
vertices, separated by the difference of two independent
samples of that entry. Repeat in order for the remaining
slopes, applying Cauchy's inequality also in the increments
already chosen. At each step all translated copies of
the factor being removed are invariant under the new
translations. There is no wrap in the first coordinate
on the support of the copies of $V$, since all shifts
together have size at most $2\ell T<M/2$. Thus the
$2^\ell$-th power of the correlation is bounded by the
box of $V$ at these slopes. Averaging over $n$ gives
\[
                      \B_{(\ell)}(V)\gg X^{-P\eps}.
\]

If \eqref{eq:conc} fails, take a sequence along which
$\mathcal E_{D_*+1}(V)=o(X^{-2P\eps})$. We may take the
initial nonzero vertex functions in \eqref{eq:mixed} to
be the corresponding copies of $V$ or $\ov V$. Apply
Lemma~\ref{lem:step} in the order of Lemma~\ref{lem:budget}.
Every subsequent centre is zero, so the smaller choice of
$d$ is available. The mass bound at each step implies the
little-oh assumption in \eqref{eq:input} at the next.
All window constants remain bounded in terms of the fixed
parameters since there are $(3^\ell-1)/2$ steps. The last step
gives the contradiction.
\end{proof}

The exponent of the rational mass in \eqref{eq:conc}
comes from the initial $\ell$ directions. The size of the
tested set of frequencies is controlled separately by
\eqref{eq:budget}. We need both facts to pass to products.

\section{From concentration to the bilinear estimate}\label{sec:products}

We give the passage through \cite[\S4, in particular
Lemma~4.1]{Pei} with the new parameters. The point is
that any frequency fixed in advance has a better saving
than the one we ask for in a window that moves with $m$.

For related product increments see Peluse and Prendiville
\cite[Lemma~5.3]{PelPre} and Grimmelt and Ter\"av\"ainen
\cite[Corollary~3.6]{GrTeLinear}. In the latter result
the products $b_i h_i$ are averaged over independent $b_i$.
Here \emph{the same} $m$ occurs in all the increments
$a_i m h_i$, as well as in the frequency window.

\subsect{Iterated differences}
Let $\cH_N=[-2N,2N]\cap\Z$. For $g:\F_p\to\mathbb C$
put $\Delta_t g(x)=g(x+t)\ov{g(x)}$.
Fix $a_1,\ldots,a_j\in\F_p^\times$. For $m\sim M$
and $h\in\cH_N^j$ set
\[
            g_i=\Delta_{a_i mh_i}\cdots\Delta_{a_1mh_1}g,
              \qquad 1\le i\le j,\qquad g_0=g.
\]
\begin{lem}\label{lem:spread}
Suppose $|g|\le1$, $\norm g_{U^{j+1}(\F_p)}\le X^{-c}$,
and \eqref{eq:range} holds with $\eps=\eps_j$ in
\eqref{eq:eps}. For $1\le B\le X^{\eps_j}$ and arbitrary
$b_h\in\T$ independent of $m$,
\begin{equation}\label{eq:spread}
 \E_{m\sim M,\,h\in\cH_N^j}
  \sum_{\norm{m\xi/p-b_h}\le B/N}|\wh g_j(\xi)|^2
                      \ll_{j,\gamma,c} X^{-\eps_j}.
\end{equation}
\end{lem}

\begin{proof}
We induct on $j$, first establishing
\begin{equation}\label{eq:point}
       \sup_{\xi\in\F_p}\E_{m,h}|\wh g_j(\xi)|^2
                               \ll X^{-\eps_{j-1}} .
\end{equation}
For $j=1$ the term $h_1=0$ costs $O(1/N)$. Otherwise
$a_1mh_1=y$ in $\F_p$ has $O((1+X/p)X^{o(1)})$ pairs
per $y$, by counting possible integer products and then
their divisors. By Fourier expansion and Cauchy's inequality,
\[
 \E_y|\wh{\Delta_y g}(\xi)|^2
 =\sum_\alpha|\wh g(\alpha)|^2|\wh g(\alpha-\xi)|^2
 \le\norm g_{U^2}^4.
\]
Hence the bound is
$O(1/N+X^{2\eps_1-4c+o(1)})\ll X^{-\eps_0}$.

For $j\ge2$ write $h'=(h_1,\ldots,h_{j-1})$. Differences
commute, so Fourier inversion gives
\[
 |\wh g_j(\xi)|^2
   =\E_y e_p(-\xi y)\sum_\alpha
        |\wh{\Delta_y g_{j-1}}(\alpha)|^2e_p(a_jmh_j\alpha).
\]
Average first over $h_j$ and put $B'=X^{\eps_{j-1}}$.
By a geometric sum and Parseval,
\begin{align*}
 \E_{m,h}|\wh g_j(\xi)|^2
 &\ll (B')^{-1}
   +\E_{y,m,h'}\sum_{\norm{ma_j\alpha/p}\le B'/N}
                   |\wh{\Delta_y g_{j-1}}(\alpha)|^2 .
\end{align*}
The identity $\E_y\norm{\Delta_y g}_{U^j}^{2^j}
=\norm g_{U^{j+1}}^{2^{j+1}}$ shows that
$\norm{\Delta_y g}_{U^j}>X^{-c}$ for at most a proportion
$X^{-2^jc}$ of the $y$. For the others apply the induction
hypothesis to $(\Delta_y g)(a_j\,\cdot)$ with parameters
$a_i/a_j$ for $i<j$, centre zero, and frequency $a_j\alpha$.
The range with $\eps_{j-1}$ follows from the one with
$\eps_j$. Parseval for the exceptional $y$ proves
\eqref{eq:point}.

Now use $P,D_*$ of Proposition~\ref{prop:conc} with
$\ell=2^j$. By \eqref{eq:rsize}, \eqref{eq:point} and
\eqref{eq:budget},
\begin{equation}\label{eq:pointsum}
 \E_{m,h}\sum_{\xi\in\cR(D_*+1)}|\wh g_j(\xi)|^2
       \ll X^{(3(D_*+1)+2)\eps_j-\eps_{j-1}}
       \le X^{-(2P+3)\eps_j}.
\end{equation}
Fix $h$ for which the average over $m$ in \eqref{eq:spread}
is at least $X^{-\eps_j}$. For every $m\sim M$ put
\[
 \wh V_m(\xi)=
       (1-\norm{m\xi/p-b_h}/w)_+\wh g_j(\xi),\qquad w=2B/N,
\]
with $V$ zero off $m\sim M$. The triangle is the normalized
autocorrelation on the circle of the interval $[0,w]$,
for large $X$. Its Fourier coefficients are nonnegative
and sum to one. The multiplier thus acts by a sum of
translations with coefficients of total modulus one, so
$|V|\le1$. By Parseval the correlation
$\E_{m,x} V_m(x)\ov{g_j(x)}$ on $K$ is
$\gg X^{-\eps_j}$. The factor $\ov{g_j(x)}$ is a product of
$\ell$ copies of $g$ or $\ov g$ at the arguments
$x+m\sum_{i\in I}a_i h_i$. We may apply
Proposition~\ref{prop:conc} even if some slopes coincide.
This forces mass $\gg X^{-2P\eps_j}$ on the left of
\eqref{eq:pointsum} for this $h$ before averaging over $h$.
Such $h$ have proportion $O(X^{-3\eps_j})$. The row sum
in \eqref{eq:spread} is at most one by Parseval. The
remaining $h$ already have the desired bound.
\end{proof}

\subsect{Removing the two weights}
\begin{proof}[Proof of Theorem~\ref{th:bil}]
Relabel so that $\norm{f_s}_{U^{s-1}}\le X^{-c}$.
Let $S$ denote the expression inside the absolute value
in \eqref{eq:bil}. For $0\le j\le s-2$, $h\in\cH_N^j$,
set $I=(N,2N]\cap\Z$ and put
\begin{align*}
 I_h&=\bigcap_{\omega\in\{0,1\}^j}(I-\omega\cdot h),\\
 F_{i,m,h}&=\Delta_{(c_i-c_j)mh_j}\cdots
           \Delta_{(c_i-c_1)mh_1}f_i\qquad(i>j),\\
 B_{m,h}(n)&=\E_x\prod_{i>j} F_{i,m,h}(x+c_i mn),\\
 V_j&=\frac1{M^2 N^{j+1}}\sum_h\sum_{m,m'\sim M}
       \abs{\sum_{n\in I_h}B_{m,h}(n)\ov{B_{m',h}(n)}} .
\end{align*}
The empty string of differences gives $F_{i,m,\varnothing}=f_i$.
Cauchy's inequality in $n$ removes $\beta_n$ and gives
$|S|^2\ll V_0$ on expanding and taking absolute values.

For $j<s-2$ absorb the absolute value in $V_j$ in a phase
depending on $h,m,m'$ alone. Translate $x$ by $-c_{j+1}mn$ and likewise
$x'$ for $m'$. The two factors of index $j+1$ now do
not depend on $n$. Remove them by Cauchy's inequality
in $h,m,m',x,x'$, using $|\cH_N|^j\ll_s N^j$.
The phase disappears. Opening the square in $n$ introduces
$n+h_{j+1},n$ in $I_h$. The new interval is $I_{(h,h_{j+1})}$
and each surviving factor is differenced by
$(c_i-c_{j+1})mh_{j+1}$ or its counterpart for $m'$.
Undo the translations in $x,x'$ and take absolute values
after summing in $n$. This proves $V_j^2\ll_s V_{j+1}$,
and consequently $|S|^{2^{s-1}}\ll_s V_{s-2}$.

At $j=s-2$ let $d=c_s-c_{s-1}$, and for fixed $h$ put
$b_m(\xi)=\wh F_{s-1,m,h}(-\xi)\wh F_{s,m,h}(\xi)$.
Then
\[
 B_{m,h}(n)=\sum_\xi b_m(\xi)e_p(dm\xi n),\qquad
                   \sum_\xi|b_m(\xi)|\le1 .
\]
In $V_{s-2}$ use the geometric sum on $I_h$. Pairs with
$\norm{d(m\xi-m'\xi')/p}>X^\eps/N$ cost $O_s(X^{-\eps})$.
For the remainder, replace $dm'\xi'/p$ by an arbitrary
centre, sum the absolute coefficients on the primed side,
and apply Cauchy's inequality to the unprimed coefficients.
This gives
\begin{align*}
 V_{s-2}
 &\ll_s X^{-\eps}
    +\left(\E_h\max_{b\in\T}\E_{m\sim M}
       \sum_{\norm{dm\xi/p-b}\le X^\eps/N}
             |\wh F_{s,m,h}(\xi)|^2\right)^{1/2}.
\end{align*}
A maximizing centre exists for each $h$, since there
are only finitely many subsums. In Lemma~\ref{lem:spread}
use $g=f_s(d\,\cdot)$ and $a_i=(c_s-c_i)/d$ for $i\le s-2$.
All are admissible, dilation preserves the norm, and
$F_{s,m,h}(d\,\cdot)$ has Fourier coefficient
$\wh F_{s,m,h}(\xi)$ at $d\xi$. Thus $V_{s-2}\ll X^{-\eps/2}$,
which proves \eqref{eq:bil}.
\end{proof}

\section{The gain for a fixed class}\label{sec:primes}

We explain the substitution in Li's proof. It is important
to make it at the convolution vertex in \cite[\S8.2]{Li}.
Changing a constant in the final statement of that paper
alone would give no improvement. We use its estimates for
the model, the amplification and the passage to primes.

\subsect{The convolution vertex}
Use $\gamma=1/5$, $b_0=10^{-7}$, and define, with
\eqref{eq:cost},
\begin{equation}\label{eq:c}
        c_2=b_0/5,\qquad
        c_j=\frac{c_{j-1}}{2^{2j+5}\prod_{i=1}^{j-2}A_i}
                       \quad(3\le j\le7).
\end{equation}
In this section $c_j$ are saving exponents. We claim that
\cite[Proposition~6.1]{Li} holds in order seven with
\eqref{eq:c} in place of its (40).

Indeed, let $C=\alpha*\beta$ be a Dirichlet convolution
with the two sequences supported on $u\sim U$, $v\sim V$,
bounded by a fixed power of the divisor function, and
$UV=X$, $\min(U,V)\ge X^\gamma$. Take $p_0$ prime with
$8000X<p_0<16000X$. Let $G$ be Li's model
\cite[(37)]{Li}, which retains rational phases of denominator
at most $X^{b_0}$ with smoothing in the logarithm of the
variable at scale $X^{-2b_0}$. These parameters satisfy
\cite[(36)]{Li} since $b_0<\min(\gamma/10,1/(100\cdot 2^7))$.
The bounds in \cite[(38)]{Li} give $|F|\le X^{o(1)}$ for
$F=C-G$ and
$\|\wh F\|_\infty\le X^{-b_0/2+o(1)}$ with normalized
transform on $\F_{p_0}$, using centred representatives.
Thus $\|F\|_{U^2}\le X^{-b_0/4+o(1)}$ by Parseval.

Suppose $\|F\|_{U^{j-1}}\ll X^{-c_{j-1}}$, $3\le j\le7$.
Put $D=2^j$ and
\[
  \mathcal U_j(B)=\E_{x,h} B(x)
       \prod_{\omega\ne0}\cC^{|\omega|}F(x+\omega\cdot h).
\]
In the identity $\|F\|_{U^j}^D=\mathcal U_j(C)-\mathcal U_j(G)$,
split the model as in \cite[(54)]{Li} at conductor or
absolute Mellin frequency $X^{c_{j-1}/4}\le X^{2b_0}$.
By \cite[Lemma~7.1, Lemmas~8.1--8.2, (55), (57)]{Li}, the
two model terms are bounded respectively by
\[
 X^{-c_{j-1}\delta_j/4+o(1)},\qquad X^{-c_{j-1}/2+o(1)},
 \qquad \delta_j=\frac{1}{48 D(D-1)^2(j+1)} .
\]
These estimates use the induction hypothesis and are independent
of the bilinear constant at order $j$.

For $\mathcal U_j(C)$ set $x=uv$, $y=uv+h_1$ and
$w_i=h_i-h_1$. A vertex of weight $r\ge1$ has argument
\[
       r\left(y+\frac{1-r}{r}uv\right)+\omega\cdot w .
\]
For fixed $w$ with $w_1=0$ group the factors by $r$. This
gives $j$ distinct slopes. The factor at $r=j$ is a single
translate and dilate of $F$ or $\ov F$. Normalize by
upper bounds $X^{o(1)}\ge1$ and use Theorem~\ref{th:bil}
with $s=j$, $c=c_{j-1}/2<\gamma$ and the shorter of
$U,V$ first. The prime $p_0\asymp X$ satisfies
\eqref{eq:range} for large $X$, and the normalization of
the sum costs $X/p_0$. Thus
\begin{equation}\label{eq:insertion}
       |\mathcal U_j(C)|\le
        X^{-c_{j-1}/(2^{j+4}\prod_{i=1}^{j-2}A_i)+o(1)} .
\end{equation}
This proves the analogue of \cite[(56)]{Li}. Since
$A_i\ge2^{14}$, we have
$2^{j+2}\prod_{i=1}^{j-2}A_i\ge1/\delta_j$ for $3\le j\le7$.
Taking the $D$th root of the three bounds and allowing for
the $o(1)$ proves $\|F\|_{U^j}\ll X^{-c_j}$.
The extension to a subinterval costs $O(\log X)$ by Fourier
expansion of its indicator, as in \cite[Proposition~6.1]{Li}.

\subsect{Dependence on the saving in order seven}
We detail how the remaining estimates of \cite{Li} use
$c_7$. Put
\begin{equation}\label{eq:central}
 \lambda=2^{-28}c_7,\qquad
 \nu'=2^{-19}\lambda,\quad
 \kappa'=2^{-11}\lambda,\quad \sigma'=2^{-13}\lambda,\qquad
 \nu=2^{-21}\lambda=2^{-49}c_7 .
\end{equation}
The parameters $\kappa,\sigma$ of \cite[(59)]{Li} are
$\nu,2\nu$. In particular $\nu'=4\nu$ and
$\sigma'=256\nu$. All are positive and $\nu\ll b_0$.

For clarity, let $M=UV$, $\min(U,V)\ge M^{1/5}$, and
set $Y=\sqrt{MN}$. For a fixed $a\ne0$ the consequence
of \cite[\S9, Corollary~1.3]{Li} we use is that
\begin{align}
 &\sum_{\substack{q\le Y^{1+\nu}\\(q,a)=1}}
 \abs{\sum_{u,v,n}\alpha_u\beta_v\xi_n
 \left(\ind_{uvn\equiv a\bmod q}
          -\frac{\ind_{(uvn,q)=1}}{\varphi(q)}\right)}
         \ll_{a,A}Y^2(\log Y)^{-A} .                          \label{eq:centraluse}
\end{align}
Here $Y^{1-\nu}\le M,N\le Y^{1+\nu}$. We require only
bounded sequences supported on $u\sim U,v\sim V,n\sim N$,
with the Siegel--Walfisz condition of \cite[(4)]{Li} on
$\xi$. More explicitly, on each interval in $(N,2N]$ the
discrepancy of $\xi_n\ind_{(n,d)=1}$ in a reduced class
modulo $k$ from its coprime average is
$O_B(N\tau(d)^{B_0}(\log N)^{-B})$ for all $d,k\ge1$ and
$B>1$, for some fixed $B_0$. The implied constant in
\eqref{eq:centraluse} also depends on those uniform bounds.

We check the parameter change in this deduction. In
\cite[Proposition~9.2]{Li} the reference scale $Y$ may be
independent of $\sqrt{MN}$, with the three lengths $M,N,Q$
in $[Y^{1-\nu'},Y^{1+\nu'}]$. The normalized remainder on
each of the two dyadic intervals in $(M,4M]$ has $U^7$ norm
$\ll M^{-c_7}\log M\le Y^{-c_7/2}$ by the claim just proved.
Apply \cite[Proposition~4.1]{Li} with $c=c_7/2$, so its
$\lambda$ equals \eqref{eq:central}. The same prime $p_0$ is admissible on both intervals by
taking $C_0=16001$ in that proposition. In particular we use
the multiplicity $H^9 E^4 Y^{o(1)}$ in \cite[Lemma~4.3]{Li},
where the last lift in the second copy costs $O(E^2)$
choices. The width, numerator and
saving exponents are $2^{-17}\lambda$, $2^{-10}\lambda$
and $2^{-12}\lambda$, all strictly larger than the primed
ones in \eqref{eq:central}. This allows the factors of two
and the normalization loss.

The projection to characters of conductor at most $M^{b_0/10}$
and the intermediate conductors in the same proof cost
at most $Y^{2+2\nu'-b_0/4}$ and $Y^{2+2\nu'-b_0/11}$
respectively, apart from $Y^{o(1)}$. The model phase
estimate \cite[(61)]{Li} costs at most
$Y^{2-1/2000+5b_0}$ after summation. These are all
admissible since $c_7\le b_0/5$ and
$2\nu'+\sigma'<b_0/11$. The small-modulus large sieve
in \cite[\S9.5]{Li} saves $\nu'$ up to $o(1)$ in the
exponent, and $\sigma'-2\nu>\nu'$ even allowing Li's
maximum over small rational classes. The removal of the
projection in \cite[\S9.6]{Li} needs only a fixed positive
saving and the same Siegel--Walfisz hypothesis.
This proves \eqref{eq:centraluse} with the new $\nu$.

\begin{proof}[Proof of Theorem~\ref{th:primes}]
Set $\delta=\nu/32$. We recall how the length restrictions
in \eqref{eq:centraluse} arise in \cite[\S\S10--12]{Li}.
Let $z=x^{0.16}$ and let $H_z$ be the indicator of integers
larger than one with all prime factors exceeding $z$. On
$(x,2x]$ the convolution logarithm
\[
             \sum_{j=1}^6 \frac{(-1)^{j-1}}j H_z^{*j}
\]
equals $1/r$ at $p^r$ for primes $p>z$ and vanishes
elsewhere. This follows by taking the logarithm of the
Euler product, since $z^7>2x$ for large $x$. The terms
with $r\ge2$ are negligible by the count at the end of
the proof.

Use the division into boxes of \cite[\S10]{Li} for
products in $(x,y]$, $x<y\le2x$. The boundary estimate
there saves an arbitrary power of the logarithm on choosing
the mesh fine enough. The number of retained boxes is at
most a fixed power of the logarithm. The three tests of
\cite[\S\S10.4--10.5]{Li} and \cite[Lemma~11.1]{Li} leave the
three partitions below. We order factors by decreasing size
and give the indices in each group.
\[
    (1,4)\mid(2,3),\qquad (1,2)\mid(3,4,5),\qquad
                   (1,2,3)\mid(4,5,6).
\]
Here each group has product between $x^{1/2-\delta}$ and
$x^{1/2+\delta}$. Our $\delta$ is in $(0,10^{-10})$,
so the fixed numerical margins of the tests hold. We retain
the required positive gap of $\delta/2$ between
$1/2+\delta$ and the largest modulus exponent $1/2+\delta/2$
for the dyadic scales.

Separate one factor $u$ from the first group and let $v$
be the product of the others in that group. Write $n$ for
the second product. All three are at least $z$. Each
coefficient is bounded since a number at most $2x$ with
prime factors greater than $z$ has at most six prime factors
with multiplicity. For the coefficient of $n$ one may fix
all but the least prime of one coordinate. That prime
runs over an interval, giving the required Siegel--Walfisz
condition by \cite[\S10.2]{Li}. After a bounded dyadic
subdivision we have
\[
  Y\asymp\sqrt x,\qquad
  x^{1/2-\delta}\ll M,N\ll x^{1/2+\delta},\qquad
                  \min(U,V)\gg x^{0.16}.
\]
Thus $\min(U,V)\ge M^{1/5}$, $Y^{1-\nu}\le M,N\le Y^{1+\nu}$
and $2x^{1/2+\delta/2}\le Y^{1+\nu}$ for large $x$.
This is the use of \eqref{eq:centraluse} in \cite[\S12]{Li}.
It gives the dyadic estimate there up to $x^{1/2+\delta/2}$,
using the classical theorem at the smaller moduli.

As in that section, a grid with spacing at most
$x(\log x)^{-B}$ for $B>A+3$ and monotonicity give the
endpoint maximum, using exponent $A+B+2$ at the grid
points. Between consecutive points monotonicity bounds the
additional error by the increment of the reference count,
at most $(1+x(\log x)^{-B})/\varphi(q)$. The sum of
$1/\varphi(q)$ over $q\le x$ is $O(\log x)$.
For $t\ge x(\log x)^{-A-5}$ one has
$x^{1/2+\delta/4}\le t^{1/2+\delta/2}$ for large $x$.
Sum the dyadic estimates above this cutoff with $A+2$ in
place of $A$. In the initial segment count all integers,
allowing an extra one per modulus. This gives the saving with
$\eta_*=\delta/4=2^{-56}c_7$. Partial summation and the
prime number theorem give the version for $\psi$ on increasing the logarithmic saving
in the prime count by two. For
prime powers of exponent at least two, each $m\ne a$
occurs for at most $\tau(|m-a|)$ moduli, and $m=a$
costs $O_a(x^{1/2+\eta_*})$.

Finally $c_2>2^{-26}$ and $\sum_{j=3}^7(2j+5)=75$.
By \eqref{eq:c} and \eqref{eq:cost},
\[
  \log_2(1/\eta_*)<
  157+\sum_{j=1}^5(6-j)b(2^j)
  =4\,429\,680\,619\,159\,144
  <2^{52}.
\]
This gives \eqref{eq:primes}.
\end{proof}

\subsect{Acknowledgements}
I thank Runbo Li for suggesting the question about balanced
bilinear sums in a fixed class with no factorization condition
on the modulus. His correction to the amplification and his
explicit calculation in \cite{Li} prompted the study of the
losses in the bilinear estimate undertaken here.

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical arguments, writing, programming, bibliographic
checks and internal reviews. The accompanying Python and Lean
files concern selected finite calculations in the proof.
The analytic estimates and the main theorems are proposed
proofs and have not been formally verified. No part is
claimed to have been verified and understood by a human.

\newcommand{\hc}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\Needspace{10\baselineskip}

\end{document}